\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Exponentially long invasion cycles on random food webs}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\supp}{\operatorname{supp}}

\allowdisplaybreaks[2]
\begin{document}
\title[Exponentially long invasion cycles]{Exponentially long invasion cycles on random food webs}
\author{Deposited by Josh Winters}
\date{29 December 2026}
\begin{abstract}
We give one local rule for growth and interaction strengths under which
a path or a uniform labelled tree, with independent fair edge directions
in either case, has a simple invasion cycle of exponential length with
probability tending to one. Every consumer needs prey. Each step of this
cycle adds one species and removes one. The construction survives small
simultaneous perturbations preserving the graph. Its ingredients are a six-species
calculation and a cyclic traversal of a product of directed squares.
For diagonally stable systems we also show that testing one arrival at a
time suffices to detect cycles with nonpositive departure rates. A
separate finite certificate proves a lower bound of 95.51 percent for
the probability of a strict cycle on a path of 100 species when
multiple losses per arrival are allowed.
\end{abstract}
\maketitle

\section{One parameter rule for all sizes}

A sequence of invasions can return to its original community on a
six-species path \cite{S}. How long a sequence of distinct communities can
one traverse before returning, if the same rule for assigning parameters
is used on every web? We give a rule with only three intrinsic growth
rates. The lower bound is exponential in the number of species even when
one requires exactly one replacement per step.

Consider $x_i'=x_i r_i(x)$ with $r=b+Ax$. A community is an
$x\ge0$ with $r_i(x)=0$ for $i\in\supp x=\{i:x_i>0\}$. In the
\emph{strict invasion graph}, distinct communities are linked by
$x\to y$ if
\[
 r_i(x)>0\quad(i\in\supp y\setminus\supp x),\qquad
 r_j(y)<0\quad(j\in\supp x\setminus\supp y).
\]
Absent species that stay absent are unrestricted. A simple cycle visits
distinct vertices before closing. Chords are allowed.

Our graphs are trees, with each edge directed from consumer to prey.
Take $A=-I+K$, where $K_{ij}=10=-K_{ji}$ when $i$ eats $j$, with
zeros elsewhere. Use the entire oriented tree to assign
\[
 b_i=\begin{cases}
  2 & i\text{ eats no species},\\
 -1 & i\text{ eats at least one species and is eaten},\\
 -2 & i\text{ eats at least one species and is never eaten}.
 \end{cases}
\]
In particular a consumer cannot occur at positive equilibrium abundance
in the absence of all its prey. A missing neighbour can affect the rule
for $b_i$ through its place in the tree.

\begin{theorem}\label{long}
For the following two distributions on $n$ species, set
\[
\begin{array}{ll}
 \text{a fixed path with independent fair edge directions}
      &\alpha=72/5329,\\
 \text{a uniform labelled tree with independent fair edge directions}
      &\alpha=e^{-6}/64 .
\end{array}
\]
For any $0<\eta<\alpha$, with probability tending to one the strict
graph contains a simple directed cycle of length at least
$4^{(\alpha-\eta)n}$. Each step adds one species and removes one.
On the same event this holds simultaneously for all perturbations of
each intrinsic growth rate, diagonal entry and directed edge coefficient
by at most $1/200$ in absolute value, with nonedges unchanged.
\end{theorem}

The probability concerns the graph only. There is no random assembly
process in the theorem. In particular a long cycle need not be a
likely route under a particular immigration law. The construction uses
separated groups of interacting residents in a connected web. It does
not require a single replacement to propagate across the entire web.

\paragraph{Context.}
Invasion graphs enter permanence tests \cite{HS,SS}. Serv\'an and
Allesina \cite{SA} study sequential assembly in competitive systems.
Spaak, Adler and Ellner \cite{SAE} examine perpetual turnover in
two-trophic-level communities. Calleja-Solanas et al.\ \cite{C}
distinguish cycles according to the sizes of the constituent communities.
Our main construction keeps that size fixed. Senge \cite{S} studies
which undirected food webs admit a cycle for some directions and
parameters. Here the parameters are fixed by the rule above, and we ask
for a quantitative length bound in random orientations. Under diagonal
stability, strict arrows correspond to a subset of the connecting orbits
characterized in \cite[Theorem 3.2]{B}. A cycle of replacements does
not assert a periodic orbit. The local four-step example below also occurs
in the companion paper \cite{P}, which varies the parameters to
classify orientations.
Here we use its particular growth vector and prove the required
perturbation estimates directly.

\section{The local calculation}

Number six consecutive species $0,\ldots,5$. Write $+$ when the left
species eats the right one, and $-$ otherwise. Take the internal signs
$+\,-\,-\,+\,-$. Require no other edges at $1,\ldots,4$, no exterior
predator at 0, and at least one exterior predator at 5. Hence
$b=(-2,2,-1,-2,2,-1)$ on this interval. Outside abundances are zero.
The four supports below, listed as strings of indices, give a cycle in
row order, with the last followed by the first. The middle column gives
the positive entries in support order. The last two columns are the
rate of the next entrant and minus the rate of the species just lost.
\[
\begin{array}{cccc}
\toprule
 \text{Support}&\text{Abundances}&\text{Entry}&\text{Loss}\\
\midrule
1234&(3212,1739,2008,522)/10301&11518/10301&5081/10301\\
0134&(18,22,18,22)/101&119/101&61/101\\
0145&(18,22,12,19)/101&119/101&82/101\\
1245&(12,19,12,19)/101&108/101&82/101\\
\bottomrule
\end{array}
\]
Each row follows by solving $(I-K)_{SS}x_S=b_S$ on the indicated
support $S$, or by substitution. The smallest abundance exceeds $0.05$
and all tested rate margins exceed $0.49$.

\begin{lemma}\label{pert}
The same support cycle works for all perturbations in
Theorem~\ref{long}.
\end{lemma}
\begin{proof}
On each support the inverse of $I-K_{SS}$ has Euclidean operator norm
at most one, since $u^\top(I-K_{SS})u=\|u\|^2$. The perturbation of the
matrix has row and column absolute sums at most $3\epsilon$ with
$\epsilon=1/200$, hence operator norm at most $3\epsilon$. In particular
the new matrix is invertible. Every old abundance is below $1/3$, so
$\|x_S\|\le2/3$. Subtracting the balance equations bounds the change
in norm by
\[
 t=\frac{2\epsilon+3\epsilon(2/3)}{1-3\epsilon}=\frac4{197}.
\]
The error in each tested missing rate is bounded by
$\epsilon+2(10t+\epsilon(1/3+t))<0.42$. This preserves all signs,
including positivity. Exterior coefficients multiply zeros.
\end{proof}

\begin{lemma}\label{product}
With $k\ge1$ disjoint copies and no edge between copies, the strict graph
contains a simple directed cycle of length $4^k$ with one replacement
per step.
\end{lemma}
\begin{proof}
Hold all remaining vertices absent. The $4^k$ combinations of local
communities give distinct communities. Any one coordinate can advance
on its directed square. Given a cyclic listing of $4^{k-1}$ old
combinations, $k\ge2$, at row $j$ starting with zero, traverse the four
values of the new coordinate in cyclic order starting at $-j\bmod 4$.
The last value is $-(j+1)\bmod 4$. Take the old step with that value
fixed. Divisibility of the old length by four closes the tour. The first
square starts the induction.
\end{proof}

\section{Counting separated occurrences}

\subsection*{Paths}
Both seven-edge words
\[
 U=-\,+\,-\,-\,+\,-\,-,\qquad
 V=+\,+\,-\,+\,+\,-\,+
\]
supply a copy on their six interior vertices, the second by reversal.
Reading from left to right, stop at the first completed word and
restart just after its last edge. Adjacent blocks can share a vertex
held absent. Their interiors have no edge between them.

Here is an exact waiting-time calculation. State 0 is the empty prefix,
$1,\ldots,6$ are the corresponding nonempty proper prefix lengths of
$U$, and $7,\ldots,12$ are lengths one to six of $V$. Retain the
longest suffix that is such a prefix, stopping at a full match $*$.
In each three-column group following the state, the first two entries
are successors and the last is the expected additional waiting time.
\[
\begin{array}{crrr@{\qquad}crrr}
\toprule
 i&-&+&E_i&i&-&+&E_i\\
\midrule
0&1&7&5329/72&7&1&8&2629/36\\
1&1&2&73&8&9&8&1279/18\\
2&3&8&71&9&1&10&1243/18\\
3&4&2&1241/18&10&3&11&568/9\\
4&1&5&584/9&11&12&8&995/18\\
5&6&8&493/9&12&1&*&75/2\\
6&*&2&73/2\\
\bottomrule
\end{array}
\]
Indeed $E_*=0$ and $E_i=1+(E_{i-}+E_{i+})/2$ with successor indices
given in the table. This system has a unique solution since disjoint
seven-edge trials give a geometric tail from every state. Successive
waiting times are independent with this common law from state 0, by
independence of the unread signs. The weak law applied to the first
$\lceil(72/5329-\eta)n\rceil$ waiting times puts their sum below $n-1$
with probability tending to one. Lemmas~\ref{pert} and \ref{product}
give the first assertion.

\subsection*{Labelled trees}
For $n>12$, let $X$ count pendant paths of six vertices, ordered from
the leaf towards their attachment. Require the five internal signs above
and a sixth edge on which the attachment vertex eats vertex 5.
Each cut determines at most one qualifying list, since the leaf and
attachment fix its order. Distinct qualifying paths are disjoint. Each is the small side of an
edge cut. Two such sides must be nested, disjoint or have union the
whole tree, as is seen by deleting the two edges. Equal sizes and
$n>12$ leave only disjointness. Adjacency would exhaust the tree.

For $r=1,2$ and the falling factorial $(a)_j$ we have
\[
 \mathbb E[(X)_r]=
 \frac{(n)_{6r}(n-6r)^{n-6r-2+r}}{64^r n^{n-2}} .
\]
Choose the $r$ ordered lists of distinct labels, use Cayley's formula
on the remaining labels, then choose an exterior attachment for each
list. A single remaining label gives one tree. The $6r$ prescribed signs
cost a factor $64^{-r}$. For fixed $r$ the expression equals
$(ne^{-6}/64)^r(1+O(n^{-1}))$. Hence $\operatorname{Var}X=O(n)$ and
$X/n$ converges in probability to $e^{-6}/64$. Apply the two lemmas
again to finish Theorem~\ref{long}.

The tree constant is small. At $n=100$ the lower bound
$(\mathbb E X)^2/\mathbb E X^2$ on the chance of at least one such
copy is only about $0.0042$. The path probabilities below use a
different distribution.

\section{Detecting cycles by single arrivals}

The preceding proof needs no census. To find additional local
examples efficiently, we give a reduction valid beyond trees. Let
$H$ be positive diagonal and suppose $HA+A^\top H$ is negative
definite. Let $D$ require only nonpositive rates for departing species
at the target, $W$ additionally require nonnegative entry rates and
$C$ require positive entry rates with nonpositive departure rates.
Write $S$ for the subgraph of $C$ with exactly one entrant per step.
All have the same communities and no self-loops. The graph $C$ is the
connection graph in \cite{B}.

\begin{theorem}\label{single}
The four graphs $D,W,C,S$ are acyclic simultaneously. In this case
each $D$ arrow can be replaced by a nonempty $S$ path using only
species in the union of the two endpoint supports. In particular
they have the same topological orderings. If no missing species has
zero rate at any community, the conclusion also holds for the strict
invasion graph.
\end{theorem}
\begin{proof}
For each permitted set $U$ a saturated community is supported in $U$
and every missing member of $U$ has nonpositive rate. This is the
linear complementarity formulation used for invasion graphs
\cite{A,B}. To see existence and uniqueness directly, restrict the
data to $U$ and consider the map
\[
 z\longmapsto [z+\delta H(b+Az)]_+.
\]
For a unit vector $v$ the squared norm of the linear part applied to
$v$ is $1+\delta v^\top(HA+A^\top H)v+\delta^2\|HAv\|^2$, uniformly
below one for small enough $\delta>0$. Clipping to the nonnegative
orthant is nonexpansive. The unique fixed point is precisely the
saturated community. The empty pool gives zero.

Let $F(U)$ be its support. Each feasible support identifies a unique
community, since that community is saturated on its support. A $D$
arrow from $R$ to $T$ says exactly that $R\ne T$ and $F(R\cup T)=T$.
If species $i$ has positive rate at $R$ and is absent, then
$F(R\cup\{i\})$ contains $i$. Otherwise its community would be saturated
on $R$ and coincide with the old one, contradicting the positive rate.
This gives the unique $S$ successor for that entrant.

Suppose $S$ acyclic and fix the $D$ arrow above. Start at $R$ and stay
inside $U=R\cup T$. At any reached support $Q\ne T$ some member of
$T\setminus Q$ has positive rate. Otherwise $Q$ and $T$ would both be
saturated on $Q\cup T$, since $T$ is saturated on $U$. Take any such
entrant and its $S$ successor. Finiteness and acyclicity force the
process to end at $T$. This proves the path claim. The inclusions
$S\subseteq C\subseteq W\subseteq D$ prove the equivalence.
Without ties the strict graph equals $C$.
\end{proof}

Strict departure matters at ties, as also seen in
\cite[Proposition 3.5]{B}. For a predator--prey example take unit
growth and $A=-I+K$ with $K_{21}=K_{32}=K_{13}=1$ and $K$ skew.
The singleton states cycle in $S$, with entry rate two and departure
rate zero. There is no positive two-species solution. The full
community has unit abundances. It has no outgoing strict arrow
and the empty state has no incoming one. Thus the strict graph is
acyclic.

\subsection*{Application to the fixed rule}
On any support $U$, $I-K_{UU}$ is the identity modulo ten.
Its determinant is one modulo ten, so clearing this denominator in
an absent rate gives an integer congruent to $b_i$ modulo ten.
None vanishes. Theorem~\ref{single} therefore applies to strict cycles.

Test feasibility of each support by solving its equilibrium equations.
For a feasible set $U$, $F(U)=U$. Otherwise try omitting each $i\in U$
and use $F(U\setminus\{i\})$ if the rate of $i$ there is nonpositive.
Some omission works by considering a species absent from the saturated
community. This recurrence computes all $F$ in increasing order of
cardinality. For each feasible support and each missing positive-rate
species, insert its single successor. There are at most $n2^n$ such
arrows. Direct principal solves use $O(n^3 2^n)$ arithmetic operations.
The method is exponential and the operation count ignores bit lengths.

\section{A finite lower bound on paths}\label{finite}

The next result uses a finite certificate. Its proof requires only
positive examples, so an incomplete search for other cycles would not
weaken the bound.

\begin{proposition}\label{hundred}
For the fixed path rule at least
$605415883955557135315501258582$ of the $2^{99}$ orientations on 100
vertices have a strict cycle, a proportion exceeding $95.51\%$.
With probability tending to one a path on $n$ vertices has a simple
strict cycle of length at least $4^{\lfloor n/39\rfloor}$.
These two statements hold under simultaneous perturbations of size
$10^{-7}$ as in Theorem~\ref{long}. Here one arrival may displace more
than one species.
\end{proposition}

\begin{proof}
A word of $m+1$ signs specifies the edges of an $m$-vertex interval
including one exterior edge at each end. On the interval indexed from
zero, $i$ has as many prey as there are true statements among
$w_i=-$ and $w_{i+1}=+$. Keep outside abundances zero. A full path
is represented by prepending the opposite of its first sign and
appending the opposite of its last sign. These fictitious signs
preserve the basal or top role of its endpoints.

The appendix supplies 419 records. Reversing order and interchanging
signs, then removing duplicate words, gives a dictionary $\mathcal W$
of 790 words. The finite checks used below are given explicitly so
they can be repeated without cycle search.

\smallskip
\noindent\emph{Local signs.} Decode the support lists as in the appendix.
Check distinctness, support indices in range, closure, a single entrant
on each step, and at least four rows per list. On each support $U$
compute $x_U=(I-K_{UU})^{-1}b_U$ with other entries zero.
For each row with preceding support $P$ and next support $Q$ take
the minimum of the entries in the following three lists together:
\[
 (x_i)_{i\in U},\qquad (r_i(x))_{i\in Q\setminus U},\qquad
 (-r_i(x))_{i\in P\setminus U}.
\]
The minimum over all 3,235 stored rows exceeds $1/10000$.
Reflection preserves the tests. These inequalities can be checked
with integers by multiplying by the positive determinant.
As in Lemma~\ref{pert}, for $\epsilon=10^{-7}$ and $m\le20$ we have
$\|x\|\le 2\sqrt{20}<9$ and the change in abundance norm is at most
$(5+27)\epsilon/(1-3\epsilon)<3.21\cdot10^{-6}$. The rate error is at
most $\epsilon+2(10\cdot3.21\cdot10^{-6}+10\epsilon)<10^{-4}$.

\smallskip
\noindent\emph{Counting.} Use the proper prefixes of $\mathcal W$
including the empty string. For prefix $u$ and sign $c$, discard the
transition if $uc$ ends in any dictionary word. Otherwise put
$\delta(u,c)$ equal to the longest suffix of $uc$ in the prefix set.
Start with a single count on the empty prefix. Each free sign sends
the count at $u$ once to each surviving successor, adding counts at
equal destinations. Thus the sum after $j$ signs counts avoiding
strings, by induction.

For a full path of $n$ vertices first choose the first actual sign $c$,
apply the two signs $-c,c$ in order and remember $c$ as last sign.
Apply $n-2$ free signs, updating the last sign in the state. Finally
apply just the opposite of the last sign. Subtract the surviving
count from $2^{n-1}$. The resulting counts of paths with a hit are
\[
\begin{array}{c|rrrr}
n&10&20&50&100\\ \hline
\text{hits}&48&178880&427606159719968&605415883955557135315501258582.
\end{array}
\]
A hit supplies a cycle since the edge signs used to determine the
growth of each interior species are unchanged. Unchanged absent
species need not have negative growth.

\smallskip
\noindent\emph{Waiting times.} Without padding let $q_j$ be the
avoiding count after $j$ signs divided by $2^j$, including $q_0=1$.
For first hit time $T$ disjoint blocks give
$q_{200a+b}\le q_{200}^a q_b$ for $0\le b<200$. The same recurrence
gives
\[
 \mathbb E T\le\frac{\sum_{j=0}^{199}q_j}{1-q_{200}}
 =\frac{62397521825671839793295334071725239164964032044690146860663792}
 {1604329850458045668523642638841832192948178975986899894388021}
 <39.
\]
Restarting at each match therefore gives at least $\lfloor n/39\rfloor$
separated copies with high probability by the weak law.

Select four states in cyclic order on each local cycle. Use the tour
in Lemma~\ref{product} on those four choices, expanding each advance
into the corresponding directed arc. A new intermediate row has exactly
one unselected coordinate. It identifies the advancing copy and the
interior of its arc identifies the local starting choice. All other
coordinates stay fixed, determining the starting tuple. Thus no
intermediate row repeats. This proves the length bound.
\end{proof}

\subsection*{How the words were found}
For each interval length from two through twenty, mark a sign word
as cyclic if its one-sign-shorter prefix or suffix has already been
marked. Otherwise apply the single-arrival test to its interior
and record a simple cycle if one is found. An interval of one vertex
cannot cycle. The inheritance step is valid because the boundary
signs travel with the shorter word. For the implementation on paths,
feasibility factors over occupied runs. After inserting a species,
only the two neighbouring runs and the new species need to be
saturated together, since the remaining runs are disconnected in
the permitted pool. Thus the saturated supports of all contiguous
intervals can be tabulated in advance.

The search reported 178,880 cyclic full paths among 524,288 directions
at 20 species. A second enumeration through 20 species tested $D$
directly. For each orientation up to reflection, enumerate feasible
supports by occupied runs. At target $T$, its predecessors are precisely
the other feasible supports avoiding every missing species of positive
rate at $T$. Repeatedly delete targets without a remaining predecessor.
A nonempty remainder detects a cycle. This gave the same counts.
Exactness relies on computation. The appendix certifies the lower
bound independently of both searches. The optimal growth exponent of the longest cycle,
and the corresponding question for a random invasion sequence,
remain open here.

\appendix
\section{The path certificate}\label{cert}

The two data pages at the end give records of the form
\texttt{word/support:steps}, separated by whitespace.
The numbers are decimal. For the word, read bits from least to most
significant, omitting the highest one, which marks the length.
A one is $+$ and a zero is $-$. For the starting support, bit $i$
indicates species $i$. The step string groups each capital with all
lowercase letters up to the next capital. Add the capital and remove
the lowercase species simultaneously, using A or a for 0, B or b for
1, through T or t for 19. The final step returns to the start.

For example \texttt{219/27:CaFdAcDf} encodes $V$ and starting
support 27. The first step gains 2 and loses 0, giving 30. The
remaining steps give 54, 51 and 27. A reflected record reverses the
vertex numbering, complements the reversed edge signs and preserves
the time order. There are 48 words fixed by this reflection, so the
number of distinct words is $2\cdot419-48=790$.

\section*{Research disclosure}
OpenAI Codex developed the mathematical arguments, wrote the verification
code and prepared this manuscript. Claude Opus 5.6 and Fable 5.2 reviewed
earlier material. Theorem~\ref{long} uses the displayed local calculation and
waiting times. Codex also replayed the certificate by integer elimination
and counted matches independently by tracking all active prefixes.
Proposition~\ref{hundred} uses a computer-assisted
verification of the records below. A separate Lean check treats only
a conditional ordering argument for the single-arrival reduction.
 This work is entirely AI-generated. No human authorship, understanding or verification is claimed. Josh Winters accepts responsibility for the deposit.

\clearpage
\noindent\textsc{Path certificate, sheet 1 of 2.}
{\fontsize{7.4}{8.45}\selectfont
\begin{verbatim}
219/27:CaFdAcDf 875/111:EcHfCeFh 1179/219:CaIgFdAcGiDf 1746/243:CaIgDfAcGiFd 2971/987:CaFdAcDf
3489/447:GeJhEgHj 3495/447:GaeJhEdADgHj 3499/447:GeJhEgHj 4763/1779:DfCaIgFdAcGi 6993/975:EcKiFdhCDeIkHf
6994/990:AcKiFdhCaDIkHf 11883/3951:EcHfCeFh 11931/3326:JIdAcDfjCaFi 12113/4047:EcFdhCDeHf
13979/1791:IgLjGiJl 13995/1791:IgLjGiJl 17231/1775:LIfEabMiFeBEhAeIlmHi 17743/4060:MiFeBEhAeImHfEab
17751/4062:MiFhAeImHfEa 18855/3519:GaeMkJhEdADgKmHj 19051/7119:FhEcKiHfCeIk 19099/7923:DfCaIgFdAcGi
23887/6620:KJiFeBEhAeIkHfjEab 23889/6619:KJiFdhCDeIkHfjEc 23895/6622:KJiFhAeIkHfjEa
24219/8094:FdAcGiDfCaIg 27953/3903:GeMkHjEgKmJh 27954/3903:GaMkHjAgKmJh 27985/3955:CDeMkHfjEcFgKmJhGd
27986/3903:GaMkHfjAcFgCKmJh 28241/3959:DeMiHfEcImFdhC 28247/3966:AeMiHfEaImFh 28258/3951:EaMiHfAeImFh
28322/3311:JIhEadMiHeDEfAeIjmFi 45453/14331:LhCgHklGKc 45753/14323:LDhCgHlGcd 47527/15807:GaeJhEdADgHj
47531/15807:GeJhEgHj 47723/13307:LKfCeFhlEcHk 47771/16347:CaFdAcDf 47801/13247:LKjGcdiJlIkDhCgH
48433/16191:GeHjEgJh 48465/16187:GdCDeHfjEcFgJh 55713/8175:NhEgHnGe 55719/8174:NhEdADgHnGae
55915/7167:KiNlIkLn 55961/7167:KiNlIkLn 55963/7923:DfCaNlIgkFdAcGLnKi 55969/7167:KeiNlIhEgHkGLn
55975/7167:KaiNlIdADkLn 55979/7167:KiNlIkLn 74575/26351:LIfEabMiFeBEhAeIlmHi 74583/26351:LIfEaMiFhAeIlmHi
75419/14079:IgOmLjGiMoJl 76199/28479:HjGaeMkJhEdADgKm 76395/31695:FhEcKiHfCeIk 76443/32499:DfCaIgFdAcGi
85591/28542:AeMiHfEaImFh 85839/28623:EabFMeiBEhAeImHf 85847/28623:EaMiFhAeImHf
90959/28668:MeiBEhAeIlmHiLIfEabF 90967/28638:MiFhAeIlmHiLIfEa 91471/28668:MeiBEhAeImHfEabF
91479/28638:MiFhAeImHfEa 95537/26479:MLkHjEgKmJhlGe 95545/26483:MLkHgDGjCgKmJhlGcd
95547/26483:MLkHgDGjCgKmJhlGcd 95567/26479:MLkHfjEabKmJiFeBEhAeIl 95569/26479:MLkHfjEcFgKmJhlGdCDe
95575/26479:MLkHfjEaKmJiFhAeIl 95577/26491:MLkHjCgKmJhlGc 95629/26431:MLkHjGcKmJhlCg
96875/32379:HfCeIkFhEcKi 111441/16335:EcOiFdhCDeIoHf 111447/16335:EaOiFhAeIoHf
111825/15615:IcgOmJlGdCDiMoLj 111826/15615:IgOmJlGiMoLj 111921/15855:EgOmJhlGeHMoLj
111953/15615:IcgOmJhlGdCDeHiEMoLj 111954/15838:AcFgCOmJhlGaHMoLfj 112946/15870:AgOkJhGaKoHj
112977/15835:FgOkJhGdCDeKoHfjEc 112985/15867:CgOkJhGcKoHj 113037/15807:GcOkJhCgKoHj
113293/13247:LKjGcfOkJgFGhCgKloHk 113319/13247:LKjGaiOkJIdhADgKloHk 142135/32751:PlEaLpAe
190107/63231:IgLjGiJl 190123/63231:IgLjGiJl 190887/53230:NMhEdADgHjnGaeJm 190891/53231:NMhEgHjnGeJm
191083/65391:EcHfCeFh 191131/65526:AcDfCaFd 193745/64767:IcgJlGdCDiLj 193873/64767:IcgJhlGdCDeHiELj
222875/32758:AcDgPjGfCaFiJpId 223649/28655:MhEgHkPnKjGeJmNp 223655/28671:MkPnKmNp 223659/28671:MkPnKmNp
223851/31695:FhEcPnKimHfCeINpMk 223899/28671:MkPnKmNp 223905/30959:JIhEgPnKimHIjGeiNpMk
223911/30974:JIdhADgPnKimHIjGaiNpMk 275791/28655:PMfEabQiFeBEhAeIpqHm 276047/28655:PMfEabQmFeBElAeMpqLm
283983/65500:QiFeBEhAeIqHfEab 283991/65022:QmJlAiMqLjIa 284239/65500:QmFeBElAeMqLfEab
284247/65502:QmFlAeMqLfEa 289191/56814:QNkJhEdADgKmqHjGaeMn 289447/56767:GaiQNkJIdhADgKiqHIjn
298299/105407:NKhGcdOkHgDGjCgKnoJk 301723/65267:DfCaInFiQoNlIdAcOqLi 301735/56319:KaiQoNlIdADkOqLn
303951/130780:FeBEhAeIlmHiLIfEabMi 303959/130782:FhAeIlmHiLIfEaMi 304795/113919:JlIgOmLjGiMo
305575/126783:HjGaeMkJhEdADgKm 305579/126783:HjGeMkJhEgKm 305771/129999:FhEcKiHfCeIk
305819/130803:DfCaIgFdAcGi 342413/114111:GcOkJhCgKoHj 342669/111551:LKjGcfOkJgFGhCgKloHk
342695/111551:LKjGaiOkJIdhADgKloHk 343309/114495:GcOkHjCgKoJh 343355/114495:GcdHOgkDGjCgKoJh
363175/113918:OkJIdhADgKinoHINjGai 363193/113907:OkJIDhCgKinoHINjGcdi 363789/114555:OkHjCgKnoJkNKhGc
363833/114675:OgkDGjCgKnoJkNKhGcdH 363835/114675:OgkDGjCgKnoJkNKhGcdH 365837/114555:OkHjCgKoJhGc
365881/114675:OgkDGjCgKoJhGcdH 365883/114675:OgkDGjCgKoJhGcdH 365913/114555:OkHjCgKoJhGc
365965/114495:OkHjGcKoJhCg 367259/130803:DfCaIgFdAcGi 380209/126399:JhGeMkHjEgKm
380503/126846:AeMiHfEaImFh 382161/105915:ONmJlGdCDiMoLjnIcg 382187/105935:ONmJiFIlEiMoLjnIef
382257/105919:ONmJhlGeHMoLjnEg 382265/105919:ONmJhlGcdMoLkHgDGjCgKn 382267/105919:ONmJhlGcdMoLkHgDGjCgKn
382287/105980:ONmJeBElAiMoLjnIab 382289/105915:ONmJhlGdCDeHiEMoLjnIcg 382295/105982:ONmJlAiMoLjnIa
382297/105919:ONmJhlGcMoLkHjCgKn 382349/105979:ONmJhlCgMoLkHjGcKn 382513/105727:ONmJlIeMoLjnEi
385871/126940:MiFeBEhAeIlmHiLIfEab 385873/126939:MiFdhCDeIlmHiLIfEc 385879/126942:MiFhAeIlmHiLIfEa
387489/129519:JhEgKmHjGeMk 387495/129518:JhEdADgKmHjGaeMk 387499/129519:JhEgKmHjGeMk
387739/129278:JIdAcKimDfCaIjFiMk 387745/129263:JIhEgKimHIjGeiMk 387751/129278:JIdhADgKimHIjGaiMk
387769/129267:JIDhCgKimHIjGcdiMk 445745/65343:GeQkHjEgKqJh 445746/65343:GaQkHjAgKqJh
445777/65339:GdCDeQkHfjEcFgKqJh 445785/65343:GcQkHjCgKqJh 445837/65403:CgQkHjGcKqJh
447281/62463:KeQoLnEkOqNl 447282/62463:KaQoLnAkOqNl 447287/63486:AeQoLnEaOqNl 447313/62463:KiQoLnIkOqNl
447697/63419:GdCDiQoLjnIcgJOqNl 447698/63423:GiQoLjnIgJOqNl 447793/62463:KeQoLjnEgJkGOqNl
447794/62463:KaQoLnAkOqNl 447825/62463:KiQoLjnIcgJkGCOqNl 447826/62463:KaQoLfnAcFkCOqNl
447831/61918:KJiFhAeQoLjnIJkHfjEaOqNl 451407/124655:LIfEabMiFeBEhAeIlmHi 451409/124655:LIfEcMiFdhCDeIlmHi
451415/124655:LIfEaMiFhAeIlmHi 451921/63479:DiQmLjIcgJhGdCDeHfEcMqFdlC 451938/63471:EaQmLfAeMqFl
452145/63231:IeQmLjEiMqJl 452194/63471:EaQmLfAeMqFl 453026/53231:NMhEadQmHeDEjAeMnqJm
453169/52991:NMlIehQmLiHIjEiMnqJm 578903/113519:HfjEaROlKJiFhAeLjrIJko
726359/227806:PlKJiFhAeLjopIJOkHfjEa 727975/229311:PlGkLopKOg 727993/229311:PlGkLopKOg
732071/229183:PHlGkLpKgh 732089/229183:PHlGkLpKgh 733497/260031:LhGcdHDlCg 760231/253934:NhEdADgHnGae
760427/252927:KiNlIkLn 760473/252927:KiNlIkLn 760475/253683:DfCaNlIgkFdAcGLnKi 760487/252927:KaiNlIdADkLn
760491/252927:KiNlIkLn 763547/212927:POjGiJlpIgLo 763563/212927:POjGiJlpIgLo 764327/261567:GaeJhEdADgHj
764331/261567:GeJhEgHj 764523/262107:CeFhEcHf 764571/211955:POnKimDfCaIjFiNpMkoJIdAc
764583/211775:POnKimHIjGaiNpMkoJIdhADg 764729/211967:POnKcdhmNpMoHDlCkL 764839/211967:POnKghmNpMoHlGkL
764857/211967:POnKghmNpMoHlGkL 774481/259063:KgDcLhGdCDeHfklEcFdC 774489/259071:KgLhGcHklC
774961/259071:KeLnEkNl 774993/259071:KiLnIkNl 775473/259071:KeLjnEgJkGNl 775505/259071:KiLjnIcgJkGCNl
775511/258526:KJiFhAeLjnIJkHfjEaNl 776529/261947:GdCDeHfknEcFdCDKcgNh 891499/131035:CeFiRlIhEcHkLrKf
891553/131055:RhEgHrGe 891681/130927:RHlEkLrKeh 894619/114687:OmRpMoPr 894635/114687:OmRpMoPr
895393/114687:OmRpMoPr 895399/126783:HjGaeRpMkoJhEdADgKPrOm 895401/114687:OemRpMhEHoPr
895403/126783:HjGeRpMkoJhEgKPrOm 895595/114687:OmRpMoPr 895641/114687:OmRpMoPr
\end{verbatim}
}

\clearpage
\noindent\textsc{Path certificate, sheet 2 of 2.}
{\fontsize{7.4}{8.45}\selectfont
\begin{verbatim}
895643/114683:OfCaFmRpMdAcDoPr 895649/126959:RpMhEgHoGPrOem 895655/114687:OmRpMoPr
903841/126655:IjGeiRnMkJIhEgNrKimH 903847/126655:IjGaiRnMkJIdhADgNrKimH
903865/126655:IjGcdiRnMkJIDhCgNrKimH 1135959/252382:NlKJiFhAeSoLjnIJkHfjEaOs
1155919/517871:LIfEabFMeiBEhAeIlmHi 1155927/517871:LIfEaMiFhAeIlmHi 1193295/421871:PMfEabQiFeBEhAeIpqHm
1193303/421631:PMjIaQmJlAiMpqLm 1193551/421871:PMfEabQmFeBElAeMpqLm 1193559/421871:PMfEaQmFlAeMpqLm
1206695/225279:MkSqPnKmQsNp 1206939/225279:MkSqPnKmQsNp 1206951/253182:NkJIdhADgKpHkSqPnKjGaiQs
1215803/523123:HgDGjCgKnoJkNKhGcdOk 1219179/455679:LnKiQoNlIkOq 1219227/456691:LiDfCaInFiQoNlIdAcOq
1219239/455679:LnKaiQoNlIdADkOq 1221455/523996:FeBEhAeIlmHiLIfEabMi 1221463/523998:FhAeIlmHiLIfEaMi
1222299/507135:JlIgOmLjGiMo 1223079/519999:HjGaeMkJhEdADgKm 1223083/519999:HjGeMkJhEgKm
1223275/523215:FhEcKiHfCeIk 1368911/458460:FeBEhAeIlHiQmLIfEabMiq 1368919/458462:FhAeIlHiQmLIfEaMiq
1373419/457983:IefJQimFIlEiMqLj 1373519/457983:IabJQemBElAiMqLj 1373527/457983:IaQmJlAiMqLj
1373775/458703:EabQmFeBElAeMqLf 1373783/458703:EaQmFlAeMqLf 1452711/455615:QmLKjGaiMkpqJIdhADgKiHPlIk
1455339/458703:QimFIlEiMpqLmPMjIefJ 1455439/458748:QemBElAiMpqLmPMjIabJ 1455447/458238:QmJlAiMpqLmPMjIa
1455695/458748:QemBElAeMpqLmPMfEabF 1455703/458718:QmFlAeMpqLmPMfEa 1463531/458703:QimFIlEiMqLjIefJ
1463631/458748:QemBElAiMqLjIabJ 1463639/458238:QmJlAiMqLjIa 1463887/458748:QemBElAeMqLfEabF
1463895/458718:QmFlAeMqLfEa 1469035/523215:FhEcKiHfCeIk 1520471/507855:EaOiFhAeIoHf
1520945/507375:EgOmJhlGeHMoLj 1522009/507387:CgOkJhGcKoHj 1522061/507327:GcOkJhCgKoHj
1522317/504767:LKjGcfJOgkFGhCgKloHk 1522343/504767:LKjGaiOkJIdhADgKloHk 1527089/425839:QPkHjEgKmqJhGeMp
1528625/423919:QPoLnEkOqNlpKe 1528657/423679:QPoLnIkOqNlpKi 1528717/423743:QPoLkHKnGckOqNlpKhCg
1528743/423743:QPoLkHKnGkOqNlpKgh 1528747/423743:QPoLkHKnGkOqNlpKgh 1529041/423679:QPoLjnIcgJOqNlpGdCDi
1529067/423679:QPoLjnIefOqNmJiFIlEiMp 1529137/423919:QPoLjnEgJkGOqNlpKe
1529145/423923:QPoLgDGnCgkOqNlpKhGcdH 1529147/423923:QPoLgDGnCkOqNlpKcd
1529169/423679:QPoLjnIcgJkGCOqNlpKi 1529175/423679:QPoLjnIaOqNmJlAiMp 1529177/423931:QPoLnCgkOqNlpKhGcH
1529229/425791:QPkHjGcKmqJhlCgHMpQPoLnGcOqNhpCg 1529393/423919:QPoLjnEiOqNmJlIeMp
1529423/423919:QPoLfinEabFOqNpIemBElAeM 1529431/423919:QPoLfinEaOqNpImFlAeM
1543437/507771:OkHjCgKnoJkNKhGc 1543481/507763:OkHgDGjCgKnoJkNKhGcd 1543483/507763:OkHgDGjCgKnoJkNKhGcd
1543505/507759:OkHfjEcFgKnoJkNKhGdCDe 1543513/507771:OkHjCgKnoJkNKhGc 1549135/517871:LIfEabFMeiBEhAeIlmHi
1549137/517871:LIfEcMiFdhCDeIlmHi 1549143/517871:LIfEaMiFhAeIlmHi 1549979/518079:LjGiMoJlIgOm
1549995/518079:LjGiMoJlIgOm 1550955/517115:LKfCeMkoFhEcKlHkOm 1551003/517115:LKfjCaFiMkoJKlIdAcDkOm
1551009/517055:LKjGeiMkoJIhEgKlHkOm 1551015/517055:LKjGaiMkoJIdhADgKlHkOm
1551033/517055:LKjGcdiMkoJIDhCgKlHkOm 1782607/262095:EabSiFeBEhAeIsHf 1782609/262095:EcSiFdhCDeIsHf
1782615/262095:EaSiFhAeIsHf 1782993/261375:IcgSmJlGdCDiMsLj 1783119/262095:EabSiFeBEhAeIsHf
1783121/262095:EcSiFdhCDeIsHf 1783127/261375:IaSmJlAiMsLj 1783345/261615:EiSmJlIeMsLj
1783375/261839:EabSImFeBElAeMsLfi 1783383/261839:EaSImFlAeMsLfi 1789137/249855:McgSqNpGdCDmQsPn
1789138/249855:MgSqNpGmQsPn 1789233/249855:MkSqNpKmQsPn 1789234/253438:AgJkGSqNpKamQsPnMj
1789265/249855:MkSqNpKmQsPn 1790801/253695:IkSqNlpKiLQsPn 1791185/249855:McgSqNlpGdCDiLmIQsPn
1791186/249855:MgSqNlpGiLmIQsPn 1791281/253423:EgJkGSqNlpKeLQsPjn 1791313/249855:MkSqNlpKiLmIQsPn
1791314/253918:AcFkCSqNlpKaLmQsPnMf 1791319/249855:MaSqNpAmQsPn 1791321/247675:MLkHjCgSqNlpKLmJhlGcQsPn
1805581/498623:NKhGcOkHjCgKnoJk 1805625/498623:NKhGcdOkHgDGjCgKnoJk 1805627/498623:NKhGcdOkHgDGjCgKnoJk
1805649/498619:NKhGdCDeOkHfjEcFgKnoJk 1805657/498623:NKhGcOkHjCgKnoJk 1807153/253935:EkSoNlKeOsLn
1807154/253950:AkSoNlKaOsLn 1807666/253950:AkSoNlKaOsLn 1807697/253915:FkCSoNlKiLjIcgJhGdCDeOsHfnEc
1807703/253295:JkHfjEaSoNlKJiFhAeOsLjnI 1807714/253310:JkHfjAeSoNlKJiFhEaOsLjnI
1807757/253887:GcSoNhCgOsHn 1808690/252927:KgSoNhGaOsHknA 1808721/252927:KcgSoNhGdCDeOsHfknEcFdCD
1808781/253947:SoNhCgOsHnGc 1808825/253939:NSoDhCgOsHnGcd 2258487/1015791:EiPlIeLp
2315599/454108:JiFeBEhAeIlTQnMLkHfjEabNltKLmq 2315607/454110:JiFhAeIlTQnMLkHfjEaNltKLmq
2413367/450558:NlAeTrQoLnEaRtOq 2413911/506334:OlKJiFhAeLqIlTrQoLkHfjEaRt
2738855/913087:IjGaiRnMkJIdhADgNrKimH 2905485/911167:RnMLkHjGcNlqrKLQmJhlCg
2927271/916287:RnKimHIjGaiNrMkJIdhADg 2927289/916287:RnKimHIjGcdiNrMkJIDhCg 2978359/1015551:IePlEiLp
3040923/1015798:AcDgPjGfCaFiJpId 3041703/1011711:MkPnKmNp 3041707/1011711:MkPnKmNp
3041899/1014735:FhEcPnKimHfCeINpMk 3041947/1011711:MkPnKmNp 3041959/1010942:MkJIdhADgPnKimHIjGaiNp
3043895/1015551:IePlEiLp 3053991/851950:RQhEdADgHnrGaeNq 3054187/851711:RQlIkLnrKiNq
3054233/851711:RQlIkLnrKiNq 3054235/851678:RQlIgkFdAcGLnrKiDfCaNq 3054247/851710:RQlIdADkLnrKaiNq
3054251/851711:RQlIkLnrKiNq 3057307/1046271:IgLjGiJl 3057323/1046271:IgLjGiJl 3058087/1048430:EdADgHjGaeJh
3058091/1048431:EgHjGeJh 3058283/847823:RQpMkoFhEcKlHkPrOmqLKfCe 3058331/1048566:AcDfCaFd
3058343/847102:RQpMkoJIdhADgKlHkPrOmqLKjGai 3088951/1011695:PMlEiLpIem 3099857/1036287:McgNpGdCDmPn
3099953/1036287:MkNpKmPn 3099985/1036287:MkNpKmPn 3101905/1036287:McgNlpGdCDiLmIPn
3102001/1034095:MLkHjEgNlpKLmJhlGePn 3102033/1036287:MkNlpKiLmIPn 3102039/1034095:MLkHfjEaNlpKJiFhAeLmIlPn
3102041/1034107:MLkHjCgNlpKLmJhlGcPn 3102093/1034047:MLkHjGcNlpKLmJhlCgPn 3565211/524190:FdAcTjGiDfCaJtIg
3565985/524143:EgHkTnKjGeJmNtMh 3565991/524142:EdADgHkTnKjGaeJmNtMh 3565995/524143:EgHkTnKjGeJmNtMh
3566235/524278:AcDTfCaFdt 3566241/522479:JIhEgTnKimHIjGeiNtMk 3566247/522494:JIdhADgTnKimHIjGaiNtMk
3566265/522483:JIDhCgTnKimHIjGcdiNtMk 3578265/458751:QoTrOqRt 3578273/458735:QhEgHkoGTrOnKeNqRt
3578279/458751:QoTrOqRt 3578475/458495:QlIkLoTrOnKiNqRt 3578521/458495:QlIkLoTrOnKiNqRt
3578523/499454:NlIdAcLTrOiqDfCaInFiRtQo 3578529/458735:QhEgHoTrOnGeiNqIRt
3578535/458494:QlIdADkLoTrOnKaiNqRt 3578539/458751:QoTrOqRt 3581595/507135:JlIgTrOmqLjGiMRtQo
3581611/507135:JlIgTrOmqLjGiMRtQo 3582369/458735:QhEgHoTrOjGeJqRt 3582375/507839:TrOjGaeJqRtQhEdADgHo
3582379/458751:QoTrOqRt 3582571/458735:QhEcHoTrOfCeFqRt 3582619/458751:QoTrOqRt
3582625/458735:QhEgHoGTrOeqRt 3582631/506110:JIdhADgKlHkTrOmqLKjGaiMnRtQoNk
3615393/506687:KlHkTpOmLKjGeiPtMkoJIhEg 3615399/506687:KlHkTpOmLKjGaiPtMkoJIdhADg
3615417/506687:KlHkTpOmLKjGcdiPtMkoJIDhCg
\end{verbatim}
}
\end{document}